\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.92in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Sharp Noncommutative Quartic Matrix Multinomial Bounds and Schatten Sp Hermitian Sandwich Majorization},
  pdfauthor={Yizhe Sun},
  pdfsubject={Matrix analysis, noncommutative multinomial inequalities, Schatten p-norms, Ky Fan majorization, Hermitian sandwich inequality, contraction parallelogram, Lean 4 formal verification},
]{hyperref}
\allowdisplaybreaks
\newcommand{\code}[1]{{\small\texttt{#1}}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Mat}[1]{M_{#1}(\C)}
\newcommand{\Herm}[1]{\mathcal{H}_{#1}}
\newcommand{\PSD}[1]{\mathcal{H}_{#1}^{+}}

\title[Matrix Multinomial Bounds \& Schatten Majorization]{Sharp Noncommutative Quartic Matrix Multinomial Bounds and Schatten \texorpdfstring{$S_{\lowercase{p}}$}{Sp} Hermitian Sandwich Majorization}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 16, 2026}
\thanks{Code, Lean~4 formalization, and scripts: \href{https://github.com/syz51/matrix-multinomial-schatten-majorization}{\nolinkurl{github.com/syz51/matrix-multinomial-schatten-majorization}}. Zenodo Concept DOI: \href{https://doi.org/10.5281/zenodo.24947251}{\nolinkurl{10.5281/zenodo.24947251}}.}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.55em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.55em}%
}
\makeatother


\begin{document}

\begin{abstract}
Motivated by the recent noncommutative binomial trace theorem of Kumar and Meka~\cite{KumarMeka2026}, we establish sharp dimension-free ordered quartic matrix multinomial bounds and universal Schatten-norm inequalities for finite-dimensional complex matrices.
First, for positive semidefinite (PSD) matrices of arbitrary dimension, passing from two to $m \ge 3$ summands strictly reverses the binomial direction: we prove the sharp ordered quartic lower bounds $\frac{8}{9}$ for $m = 3$ and $\frac{13}{16}$ for $m = 4$ (via an explicit $11$-orbit, $33$-square integer noncommutative sum-of-squares identity), together with the exact closed-form planar $m$-gon law $M_m^{\mathrm{ord}}(A_0, \dots, A_{m-1}) = 2 - \frac{6}{m^2}\cot^2(\frac{\pi}{m})$ for all $m \ge 3$.
Second, the $m = 3$ proof rests on an exact Frobenius ($p = 2$) contraction self-commutator parallelogram; extending it to all Schatten norms $1 \le p \le \infty$ uncovers the universal Ky Fan weak-majorization inequality $\lVert S^2 - 2H^2 \rVert_{(k)} \le \lVert S^2 \rVert_{(k)}$ for Hermitian sandwiches $-S \preceq H \preceq S$, the full Schatten-$S_p$ contraction parallelogram via block dilation and McCarthy--Clarkson interpolation, and explicit boundary counterexamples for unsymmetrized terms, higher powers $k \in \{3, 4\}$, and unitary conjugation.
Every original main theorem and lemma is formally verified in Lean~4 directly from standard Mathlib definitions.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Noncommutative trace, singular-value, and Schatten-norm inequalities for Hermitian and positive semidefinite (PSD) matrices play a central role in matrix analysis, operator theory, and quantum information~\cite{Bhatia1997}.
Recently, Kumar and Meka~\cite[Theorem~1]{KumarMeka2026} established the noncommutative binomial trace inequality
\[
  \tr\!\left((A+B)^k\right) \;\le\; \sum_{\ell=0}^k \binom{k}{\ell} \tr\!\left(A^\ell B^{k-\ell}\right)
\]
for all $A, B \in \Herm{n}$ and even integers $k \ge 0$, and for all integers $k \ge 0$ whenever $A, B \in \PSD{n}$ (while noting~\cite[pp.~1--2 and Footnote~2]{KumarMeka2026} that for general indefinite Hermitian matrices the bound can fail for odd $k \ge 5$).
At degree $k = 4$, this inequality states that ordering all quartic words into the form $A^a B^{4-a}$ can only \emph{increase} the trace, with exact commutator gap $\sum_{\ell=0}^4 \binom{4}{\ell}\tr(A^\ell B^{4-\ell}) - \tr((A+B)^4) = \lVert [A, B] \rVert_F^2 \ge 0$.

A natural question is what happens when we pass from two PSD matrices to $m \ge 3$ summands $A_0, \dots, A_{m-1} \in \PSD{n}$ at degree $4$.
For $m \ge 3$, interleaved words of the form $A_i A_j A_i A_k$ ($i, j, k$ distinct) enter $(A_0 + \dots + A_{m-1})^4$ with positive overlap that can outweigh the pairwise commutator terms, strictly reversing the Kumar--Meka direction below $1$.
In this paper we determine the sharp dimension-free quartic multinomial lower bounds for $m = 3$ and $m = 4$, compute the exact planar $m$-gon law for every $m \ge 3$, and develop the operator-theoretic Schatten-$S_p$ and Ky Fan majorization machinery underlying the $m = 3$ proof:
\begin{enumerate}
  \item \emph{Ordered quartic matrix multinomial bounds (Section~\ref{sec:multinomial}):} We prove the sharp dimension-free lower bounds $\frac{8}{9}$ for $m = 3$ (attained by the Mercedes-Benz qubit positive operator-valued measure, or POVM) and $\frac{13}{16}$ for $m = 4$ (attained by the planar $4$-gon POVM via an explicit $11$-orbit integer noncommutative sum-of-squares identity), together with the exact closed-form evaluation of the planar $m$-gon POVM for all $m \ge 3$.
  \item \emph{Universal Ky Fan Hermitian sandwich majorization and Schatten-$S_p$ contraction parallelograms (Section~\ref{sec:schatten}):} The proof of Theorem~\ref{thm:multinomial}(i) relies directly on an exact Frobenius ($p = 2$) contraction self-commutator parallelogram inequality (Section~\ref{sec:schatten-elem}). Extending this $p = 2$ identity to all Schatten norms $1 \le p \le \infty$ uncovers a universal Ky Fan weak-majorization theorem for Hermitian sandwiches $-S \preceq H \preceq S$ (Lemma~\ref{lem:sandwich-core} and Theorem~\ref{thm:schatten}(i)), yields the full Schatten-$S_p$ contraction parallelogram via $2n \times 2n$ block dilation and McCarthy--Clarkson interpolation (Theorem~\ref{thm:schatten}(ii)), and is complemented by explicit low-dimensional boundary counterexamples (Theorem~\ref{thm:schatten}(iii)).
\end{enumerate}

This manuscript is Paper~1 of three focused papers separated from the archival compendium under Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24864983}{\nolinkurl{10.5281/zenodo.24864983}} (Palomar Registry \mbox{\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000007\&version=1}{\nolinkurl{PALOMAR-2026-12-06-000007}}}), alongside companion manuscripts on \href{https://github.com/syz51/zhang-binomial-majorization-obstruction}{higher-order binomial majorization obstructions} and \href{https://github.com/syz51/accretive-matrix-powers-jordan-ncsos}{powers of accretive matrices via Jordan-split noncommutative sum-of-squares}.
The LaTeX source, Lean~4 formalization, and $60$-digit FLINT/SymPy verification scripts are archived at \href{https://github.com/syz51/matrix-multinomial-schatten-majorization}{\texttt{github.com/syz51/\allowbreak matrix-multinomial-schatten-majorization}} (Zenodo Concept DOI \mbox{\href{https://doi.org/10.5281/zenodo.24947251}{\nolinkurl{10.5281/zenodo.24947251}}}).

\subsection{Notation}
Throughout, $\Mat{n}$ denotes the algebra of $n \times n$ complex matrices with identity $I = I_n$, conjugate transpose $M^*$, trace $\tr(M)$, standard Euclidean inner product $\langle u, v \rangle := u^* v$ on $\C^n$, real part $\RePart(z)$ for $z \in \C$, Frobenius inner product $\langle X, Y \rangle_F := \RePart\tr(X^* Y)$, and squared Frobenius norm $\lVert M \rVert_F^2 := \RePart\tr(M^* M)$.
We write $\Herm{n}$ for Hermitian matrices, $\PSD{n}$ for PSD matrices ($A \succeq 0$), $A \preceq B$ for the Loewner order ($B - A \succeq 0$), and $S^{1/2} \in \PSD{n}$ for the unique PSD square root of $S \in \PSD{n}$.
The standard matrix units are $E_{ij} \in \Mat{n}$ (with $1$ in entry $(i, j)$ and $0$ elsewhere), and $\sigma_x = \bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ denotes the first Pauli matrix.

For $H \in \Herm{n}$ and $M \in \Mat{n}$, we write $\lambda(H) = (\lambda_1(H), \dots, \lambda_n(H))$ with $\lambda_1(H) \ge \dots \ge \lambda_n(H)$ for the sorted eigenvalues of $H$, and $s(M) = (s_1(M), \dots, s_n(M))$ with $s_1(M) \ge \dots \ge s_n(M)$ for the sorted singular values of $M$.
For $1 \le k \le n$ and $1 \le p < \infty$, the Ky Fan $k$-norm (with the convention $\lVert M \rVert_{(0)} := 0$), Schatten $p$-norm, and operator norm are
\[
  \lVert M \rVert_{(k)} := \sum_{j=1}^k s_j(M), \qquad
  \lVert M \rVert_{S_p} := \Bigl(\sum_{j=1}^n s_j(M)^p\Bigr)^{1/p}, \qquad
  \lVert M \rVert_{\mathrm{op}} = \lVert M \rVert_{S_\infty} := s_1(M).
\]
For vectors $x, y \in \R^n$ sorted nonincreasingly, \emph{weak majorization} $x \prec_w y$ means $\sum_{j=1}^k x_j \le \sum_{j=1}^k y_j$ for all $1 \le k \le n$.

\subsection{Main results}

For an ordered $m$-tuple $A_0, \dots, A_{m-1} \in \Mat{n}$, define the \emph{ordered quartic multinomial sum}
\begin{equation}\label{eq:ordered-multinomial}
  M_m^{\mathrm{ord}}(A_0, \dots, A_{m-1})
  \;:=\; \sum_{a_0 + \dots + a_{m-1} = 4} \binom{4}{a_0, \dots, a_{m-1}} \RePart\tr\!\left(A_0^{a_0} \cdots A_{m-1}^{a_{m-1}}\right).
\end{equation}
While for $m = 2$ the Kumar--Meka inequality gives $M_2^{\mathrm{ord}}(A, B) \ge \tr((A+B)^4)$ (ratio at least $1$), for $m \ge 3$ the absence of interleaved words such as $ABAC$ reverses the direction strictly below $1$.

\begin{theorem}[Noncommutative Matrix Multinomial Bounds and Planar $m$-gon Law]\label{thm:multinomial}
Let $n \ge 1$.
\begin{enumerate}
  \item[\textup{(i)}] \textup{(Sharp $m = 3$ trinomial bound.)} For all $A, B, C \in \PSD{n}$,
  \[
    \frac{8}{9}\,\RePart\tr\!\left((A+B+C)^4\right) \;\le\; M_3^{\mathrm{ord}}(A, B, C).
  \]
  Equality is attained at $n = 2$ by taking $(A, B, C) = (A_0, A_1, A_2)$ to be the regular Mercedes-Benz qubit POVM $A_r = \frac{1}{3}\bigl(\begin{smallmatrix} 1 & \bar{\omega}_3^r \\ \omega_3^r & 1 \end{smallmatrix}\bigr)$ ($\omega_3 = e^{2\pi i/3}$), where $A + B + C = I_2$, $\tr((A+B+C)^4) = 2$, and $M_3^{\mathrm{ord}}(A, B, C) = \frac{16}{9}$.
  \item[\textup{(ii)}] \textup{(Sharp $m = 4$ multinomial bound.)} For all $A_0, A_1, A_2, A_3 \in \PSD{n}$,
  \[
    \frac{13}{16}\,\RePart\tr\!\left((A_0+A_1+A_2+A_3)^4\right) \;\le\; M_4^{\mathrm{ord}}(A_0, A_1, A_2, A_3).
  \]
  Equality is attained at $n = 2$ by the planar $4$-gon effects $A_0 = \diag(1, 0)$, $A_1 = \frac{1}{2}\bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 1 \end{smallmatrix}\bigr)$, $A_2 = \diag(0, 1)$, $A_3 = \frac{1}{2}\bigl(\begin{smallmatrix} 1 & -1 \\ -1 & 1 \end{smallmatrix}\bigr)$ (a scaled, unitarily rotated copy of the $m = 4$ POVM in~\textup{(iii)}), where $S := \sum_{r=0}^3 A_r = 2 I_2$, $\tr(S^4) = 32$, and $M_4^{\mathrm{ord}}(A_0, A_1, A_2, A_3) = 26$.
  \item[\textup{(iii)}] \textup{(All-$m$ planar $m$-gon law.)} For every integer $m \ge 3$, the regular planar $m$-gon rank-$1$ PSD POVM $A_r = \frac{1}{m}\bigl(\begin{smallmatrix} 1 & \bar{\zeta}_m^r \\ \zeta_m^r & 1 \end{smallmatrix}\bigr)$ ($\zeta_m = e^{2\pi i/m}$) satisfies $S := \sum_{r=0}^{m-1} A_r = I_2$, $\tr(S^4) = 2$, and
  \[
    M_m^{\mathrm{ord}}(A_0, \dots, A_{m-1}) \;=\; 2 - \frac{6}{m^2}\cot^2\!\left(\frac{\pi}{m}\right) \;=\; \left(1 - \frac{3}{m^2}\cot^2\!\left(\frac{\pi}{m}\right)\right)\tr(S^4).
  \]
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:multinomial}(i) rests on a self-commutator parallelogram inequality for contractions at $p = 2$. Extending this identity to all Schatten norms $1 \le p \le \infty$ uncovers a universal Ky Fan weak-majorization theorem for Hermitian sandwiches $-S \preceq H \preceq S$ (which is nontrivial because $t \mapsto t^2$ is not operator monotone, so $H^2$ need not be Loewner-dominated by $S^2$).

\begin{theorem}[Universal Ky Fan Hermitian Sandwich Majorization and All-$S_p$ Contraction Parallelogram]\label{thm:schatten}
Let $n \ge 1$ and $S \in \PSD{n}$.
\begin{enumerate}
  \item[\textup{(i)}] \textup{(Universal Ky Fan Hermitian sandwich majorization.)} For every $H \in \Herm{n}$ with $-S \preceq H \preceq S$ (i.e.\ $S \pm H \succeq 0$), every $1 \le k \le n$, and every $1 \le p < \infty$,
  \[
    \lVert S^2 - 2H^2 \rVert_{(k)} \;\le\; \lVert S^2 \rVert_{(k)}
    \qquad\text{and}\qquad
    \lVert S^2 - 2H^2 \rVert_{S_p}^p \;\le\; \lVert S^2 \rVert_{S_p}^p.
  \]
  \item[\textup{(ii)}] \textup{(Full $S_p$ contraction parallelogram.)} Let $T \in \Mat{n}$ be a contraction ($I - TT^* \succeq 0$), and set $W := S^{1/2} T S^{1/2}$, $P := W^* W$, and $Q := W W^*$. Then:
  \begin{align*}
    \lVert S^2 - P - Q \rVert_{S_p}^p + \lVert P - Q \rVert_{S_p}^p &\;\le\; \lVert S^2 \rVert_{S_p}^p && (2 \le p < \infty), \\
    \lVert S^2 - P - Q \rVert_{S_p}^q + \lVert P - Q \rVert_{S_p}^q &\;\le\; \lVert S^2 \rVert_{S_p}^q && (1 < p \le 2,\; p^{-1} + q^{-1} = 1), \\
    \max\bigl(\lVert S^2 - P - Q \rVert_{S_p},\, \lVert P - Q \rVert_{S_p}\bigr) &\;\le\; \lVert S^2 \rVert_{S_p} && (p \in \{1, \infty\}).
  \end{align*}
  Moreover, under the equivalent contraction condition $I - T^* T \succeq 0$, the mirror operator satisfies $\lambda_j(2P - S^2) \le \lambda_j(S^2)$ for all $1 \le j \le n$ (complementing the immediate Weyl-monotonicity bound $\lambda_j(S^2 - 2P) \le \lambda_j(S^2)$ from $P \succeq 0$).
  \item[\textup{(iii)}] \textup{(Boundary counterexamples.)} Symmetrization over $(P, Q)$ is necessary, the quadratic exponent $k = 2$ cannot be increased to $k = 3$ or $k = 4$ even for PSD $0 \preceq H \preceq S$, and Hermitianity cannot be relaxed to unitary conjugation:
  \begin{itemize}
    \item At $S = \diag(1, 2)$ and $T = E_{21}$, $\lVert S^2 - 2P \rVert_{S_p}^p > \lVert S^2 \rVert_{S_p}^p$ for all $p \in \{1, 2, 3, 4\}$.
    \item Even for PSD $0 \preceq H \preceq S$, the higher-power analogue $\lVert S^k - 2H^k \rVert_{S_1} \le \lVert S^k \rVert_{S_1}$ fails at $k = 3$ and $k = 4$ for $S = \diag(1, \frac{1}{4})$ and $H = \frac{1}{17}\bigl(\begin{smallmatrix} 1 & 2 \\ 2 & 4 \end{smallmatrix}\bigr)$.
    \item At $n = 3$, the unitary-conjugation analogue $M = S^{1/2}(S - 2 U S U^*)S^{1/2}$ with $S = \diag(4, 2, 1)$ and cyclic shift $U = E_{21} + E_{32} + E_{13}$ satisfies $\lVert M \rVert_{S_1} = 23 > 21 = \lVert S^2 \rVert_{S_1}$.
  \end{itemize}
\end{enumerate}
\end{theorem}

Table~\ref{tab:summary} summarizes all headline bounds, sharp attainment witnesses, and boundary counterexamples established in Theorems~\ref{thm:multinomial} and~\ref{thm:schatten}.

\begin{table}[htbp]
\centering
\caption{Summary of original main results, sharp attainment witnesses, and boundary counterexamples ($S := \sum A_r$ in Rows~1--2; Row~6 abbreviates the unsymmetrized, PSD exponent $k = 3, 4$, and $n = 3$ unitary-conjugation witnesses of Theorem~\ref{thm:schatten}(iii)). Together with Lemma~\ref{lem:sandwich-core}, every row maps directly to the $8$ Table~A comparator-checked Lean~4 declarations in \code{lean/INDEX.md}.}
\label{tab:summary}
\vspace{-0.4em}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Result & Domain & Sharp Bound / Law & Attainment or Witness \\
\midrule
Thm.~\ref{thm:multinomial}(i) & $A, B, C \in \PSD{n}$ & $M_3^{\mathrm{ord}} \ge \frac{8}{9}\RePart\tr(S^4)$ & $n = 2$ Mercedes-Benz ($\frac{16}{9} = \frac{8}{9}\cdot 2$) \\
Thm.~\ref{thm:multinomial}(ii) & $A_0,\dots,A_3 \in \PSD{n}$ & $M_4^{\mathrm{ord}} \ge \frac{13}{16}\RePart\tr(S^4)$ & $n = 2$ planar $4$-gon ($26 = \frac{13}{16}\cdot 32$) \\
Thm.~\ref{thm:multinomial}(iii) & $m \ge 3$, $n = 2$ & $M_m^{\mathrm{ord}} = 2 - \frac{6}{m^2}\cot^2(\frac{\pi}{m})$ & Planar $m$-gon ($\to 2(1 - \frac{3}{\pi^2})$) \\
Thm.~\ref{thm:schatten}(i) & $-S \preceq H \preceq S$ & $\lVert S^2 - 2H^2 \rVert_{(k)} \le \lVert S^2 \rVert_{(k)}$ & Universal ($1 \le k \le n$, all $p \ge 1$) \\
Thm.~\ref{thm:schatten}(ii) & $S \in \PSD{n}$, $TT^* \preceq I$ & Full $S_p$ ($1 \le p \le \infty$) parallelogram & $p = 2$: $S = I_2, T = E_{12}$ ($2 + 0 = 2$) \\
Thm.~\ref{thm:schatten}(iii) & Boundary tests & Unsym.\ / PSD $k = 3, 4$ / $n = 3$ $U$ & $3^p + 4^p > 1^p + 4^p$; $23 > 21$ \\
\bottomrule
\end{tabular}
\vspace{-0.4em}
\end{table}

\section{Noncommutative Matrix Multinomial Inequalities}\label{sec:multinomial}

In this section we prove Theorem~\ref{thm:multinomial} in three parts: for $m = 3$, we rewrite the multinomial deficit as a commutator Gram form, pass to a contraction triple via Douglas range factorization, and apply a cube-root-of-unity combination together with the Frobenius contraction parallelogram~\eqref{eq:p2-parallelogram}; for $m = 4$, we close the remaining $\frac{1}{32}$ gap via an explicit $11$-orbit integer NC-SOS identity; and for all $m \ge 3$, we evaluate the regular planar $m$-gon POVM by decomposing $M_m^{\mathrm{ord}}$ into five index-multiplicity classes and summing the alternating phase via geometric series.

We begin by recording the classical finite-dimensional Douglas range-factorization lemma~\cite{Douglas1966} (formalized from Mathlib for completeness in Table~B of \code{lean/INDEX.md}), which converts any triple of PSD matrices $A, B, C \in \PSD{n}$ into a contraction triple inside the operator ball of $S := A + B + C$.

\begin{proposition}[Known; Douglas~\cite{Douglas1966}; formalized for completeness]\label{prop:douglas}
For every $A, B, C \in \PSD{n}$, there exist $R \in \Herm{n}$ and $E_A, E_B, E_C \in \Mat{n}$ such that $R^2 = A + B + C$, $I - (E_A^* E_A + E_B^* E_B + E_C^* E_C) \succeq 0$, and $R E_A^* E_A R = A$, $R E_B^* E_B R = B$, $R E_C^* E_C R = C$.
\end{proposition}

\begin{proof}
Set $S := A + B + C \succeq 0$ and $R := S^{1/2} \in \Herm{n}$. Since $0 \preceq A, B, C \preceq S$, every vector $v \in \ker(R)$ satisfies $\langle v, S v \rangle = 0$ and hence $A v = B v = C v = 0$, so $P_{\operatorname{ran}(R)} X P_{\operatorname{ran}(R)} = X$ for $X \in \{A, B, C\}$. Defining $E_X := (R^+ X R^+)^{1/2} \in \PSD{n}$ via the Moore--Penrose pseudoinverse $R^+$ of $R$ yields $E_X^* E_X = R^+ X R^+$, $R E_X^* E_X R = P_{\operatorname{ran}(R)} X P_{\operatorname{ran}(R)} = X$, and $E_A^* E_A + E_B^* E_B + E_C^* E_C = R^+ S R^+ = P_{\operatorname{ran}(R)} \preceq I$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:multinomial}\texorpdfstring{(i) ($\frac{8}{9}$ trinomial bound)}{(i) (8/9 trinomial bound)}}

\begin{proof}[Proof of Theorem~\ref{thm:multinomial}(i)]
Let $S := A + B + C$, and set the three skew-Hermitian commutators $X := [A, B]$, $Y := [B, C]$, and $Z := [C, A]$ ($X^* = -X$, $Y^* = -Y$, $Z^* = -Z$).
We compare $\RePart\tr(S^4)$ with $M_3^{\mathrm{ord}}(A, B, C)$ term by term:
\begin{itemize}
  \item Every $(4)$ or $(3, 1)$ word agrees identically in $\RePart\tr(S^4)$ and $M_3^{\mathrm{ord}}(A, B, C)$ by cyclicity of trace.
  \item Each $(2, 2)$ pair contributes $2\RePart\tr(ABAB - A^2 B^2) = \RePart\tr(X^2) = -\lVert X \rVert_F^2$, and cyclically $-\lVert Y \rVert_F^2$ and $-\lVert Z \rVert_F^2$.
  \item Each $(2, 1, 1)$ multiset $\{A, A, B, C\}$ has $12$ words in $S^4$ ($4$ cyclic shifts each of $A^2BC$, $A^2CB$, $ABAC$), and since $\RePart\tr(A^2 CB) = \RePart\tr(A^2 BC)$ by trace reversal, its contribution to $\RePart\tr(S^4) - M_3^{\mathrm{ord}}(A, B, C)$ is
  \[
    4\RePart\tr(ABAC - A^2 BC) \;=\; -2\RePart\tr(X Z) \;=\; 2\langle X, Z \rangle_F,
  \]
  using $\RePart\tr(BACA) = \RePart\tr(ABAC)$ and $\RePart\tr(ABCA) = \RePart\tr(A^2 BC)$; cyclically, the other two $(2,1,1)$ multisets contribute $2\langle Y, X \rangle_F$ and $2\langle Z, Y \rangle_F$.
\end{itemize}
Summing these terms yields the exact commutator-Gram identity
\begin{align}\label{eq:comm-gram}
  \RePart\tr(S^4) - M_3^{\mathrm{ord}}(A, B, C)
  &\;=\; -\bigl(\lVert X \rVert_F^2 + \lVert Y \rVert_F^2 + \lVert Z \rVert_F^2\bigr)
         + 2\bigl(\langle X, Y \rangle_F + \langle Y, Z \rangle_F + \langle Z, X \rangle_F\bigr) \nonumber\\
  &\;=\; \lVert X + Y + Z \rVert_F^2 - 2\bigl(\lVert X \rVert_F^2 + \lVert Y \rVert_F^2 + \lVert Z \rVert_F^2\bigr)
  \;\le\; \frac{1}{3}\,\lVert X + Y + Z \rVert_F^2,
\end{align}
where the inequality follows from $\lVert X + Y + Z \rVert_F^2 \le 3(\lVert X \rVert_F^2 + \lVert Y \rVert_F^2 + \lVert Z \rVert_F^2)$, i.e.\ $-2(\lVert X \rVert_F^2 + \lVert Y \rVert_F^2 + \lVert Z \rVert_F^2) \le -\frac{2}{3}\lVert X + Y + Z \rVert_F^2$.

Now apply Proposition~\ref{prop:douglas} and set $P_A := E_A^* E_A$, $P_B := E_B^* E_B$, $P_C := E_C^* E_C$, so that $A = R P_A R$, $B = R P_B R$, $C = R P_C R$ with $P_A + P_B + P_C \preceq I$.
Define the root-of-unity combination $T := P_A + \omega_3 P_B + \bar{\omega}_3 P_C$ ($\omega_3 = e^{2\pi i/3}$).
To see that $I - T T^* \succeq 0$, take any $x \in \C^n$ and let $w := T^* x = (P_A + \bar{\omega}_3 P_B + \omega_3 P_C)x$. Expanding the three nonnegative squared norms
\[
  0 \;\le\; \lVert E_A(w - x) \rVert^2 + \lVert E_B(w - \bar{\omega}_3 x) \rVert^2 + \lVert E_C(w - \omega_3 x) \rVert^2
\]
and using $\langle w, (P_A + P_B + P_C) w \rangle \le \lVert w \rVert^2$, $\langle x, (P_A + P_B + P_C) x \rangle \le \lVert x \rVert^2$, and the cross-term identity $-2\RePart\langle w, (P_A + \bar{\omega}_3 P_B + \omega_3 P_C) x \rangle = -2\lVert w \rVert^2$ gives
\[
  0 \;\le\; \lVert w \rVert^2 + \lVert x \rVert^2 - 2\lVert w \rVert^2 \;=\; \lVert x \rVert^2 - \lVert T^* x \rVert^2 \;=\; \langle x, (I - T T^*) x \rangle.
\]
Thus $T$ is a contraction. Setting $W := R T R = A + \omega_3 B + \bar{\omega}_3 C$, $P := W^* W$, and $Q := W W^*$, direct expansion with $\omega_3 - \bar{\omega}_3 = \bar{\omega}_3^2 - \omega_3^2 = i\sqrt{3}$ gives
\[
  P - Q \;=\; W^* W - W W^* \;=\; (\omega_3 - \bar{\omega}_3)[A, B] + (\bar{\omega}_3^2 - \omega_3^2)[B, C] + (\omega_3 - \bar{\omega}_3)[C, A] \;=\; i\sqrt{3}\,(X + Y + Z),
\]
whence $\lVert P - Q \rVert_F^2 = 3\,\lVert X + Y + Z \rVert_F^2$.
Combining~\eqref{eq:comm-gram} with the elementary $p = 2$ contraction parallelogram identity proved directly in~\eqref{eq:p2-parallelogram} of Section~\ref{sec:schatten-elem} yields
\[
  9\bigl(\RePart\tr(S^4) - M_3^{\mathrm{ord}}(A, B, C)\bigr) \;\le\; \lVert P - Q \rVert_F^2 \;\le\; \lVert P - Q \rVert_F^2 + \lVert S^2 - P - Q \rVert_F^2 \;\le\; \RePart\tr(S^4).
\]
Dividing by $9$ gives $M_3^{\mathrm{ord}}(A, B, C) \ge \frac{8}{9}\RePart\tr(S^4)$.
Direct $2 \times 2$ evaluation on the Mercedes-Benz POVM gives $A_0 + A_1 + A_2 = I_2$, $\tr(S^4) = 2$, and $M_3^{\mathrm{ord}}(A_0, A_1, A_2) = \frac{16}{9}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:multinomial}\texorpdfstring{(ii) ($\frac{13}{16}$ four-matrix bound)}{(ii) (13/16 four-matrix bound)}}

For $m = 4$, averaging the $m = 3$ root-of-unity contraction argument over sub-triples yields only $\frac{25}{32} = 0.78125$, leaving a $\frac{1}{32}$ gap to the planar $4$-gon value $\frac{13}{16} = 0.8125$.
To close this gap sharply for all $n \ge 1$, we use a \emph{tracial noncommutative sum-of-squares (NC-SOS)} identity, meaning an exact representation of a trace polynomial as a positive linear combination of squared Frobenius norms $\lVert F \rVert_F^2 = \RePart\tr(F^* F)$ (see~\cite{BurgdorfKlepPovh2016}).
The explicit $11$-orbit identity~\eqref{eq:13-16-sos} below was located numerically by solving a symmetry-reduced semidefinite program (a convex linear optimization problem over positive semidefinite Gram matrices encoding cyclic degree-$4$ word coefficients) and rounding the resulting Gram matrix to small integers; however, the proof itself is purely algebraic and depends in no way on the search procedure.

\begin{proof}[Proof of Theorem~\ref{thm:multinomial}(ii)]
Write $A_k = R_k^2$ with $R_k := A_k^{1/2} \in \Herm{n}$ ($k = 0, 1, 2, 3$) and let $S := A_0 + A_1 + A_2 + A_3$.
Indexing $j$ cyclically modulo $4$ and using $\lVert R_p X R_q \rVert_F^2 = \RePart\tr(A_p X A_q X)$ for Hermitian $X$, direct cyclic-trace expansion verifies the exact $11$-orbit ($33$-square) integer NC-SOS identity
\begin{align}\label{eq:13-16-sos}
  &16\,M_4^{\mathrm{ord}}(A_0, A_1, A_2, A_3) - 13\,\RePart\tr(S^4) \nonumber\\
  &\quad=\; 18\,\bigl\lVert [A_0 + A_2, A_1 + A_3] \bigr\rVert_F^2 \nonumber\\
  &\qquad + \sum_{j=0}^{1} \Bigl(
       10\,\bigl\lVert 2[A_j, A_{j+2}] + [A_j - A_{j+2}, A_{j+1} + A_{j+3}] \bigr\rVert_F^2 \nonumber\\
  &\qquad\qquad\quad + \bigl\lVert 4[A_j, A_{j+2}] + [A_j - A_{j+2}, A_{j+1} + A_{j+3}] \bigr\rVert_F^2
     \Bigr) \nonumber\\
  &\qquad + \sum_{j=0}^{3} \Bigl(
       24\,\bigl\lVert R_j (A_{j+1} - A_{j+3}) R_j \bigr\rVert_F^2
       + \bigl\lVert R_j (5 A_{j+2} + A_{j+1} + A_{j+3} - A_j) R_j \bigr\rVert_F^2 \nonumber\\
  &\qquad\qquad\quad + 2\,\bigl\lVert R_j (3 A_{j+2} + A_{j+1} + A_{j+3} - A_j) R_j \bigr\rVert_F^2
     \Bigr) \nonumber\\
  &\qquad + \sum_{j=0}^{3} \Bigl(
       4\,\bigl\lVert R_j (A_j - A_{j+1} - A_{j+2} + A_{j+3}) R_{j+1} \bigr\rVert_F^2
       + 14\,\bigl\lVert R_j (A_j - A_{j+1}) R_{j+1} \bigr\rVert_F^2 \nonumber\\
  &\qquad\qquad\quad + 18\,\bigl\lVert R_j (A_{j+2} - A_{j+3}) R_{j+1} \bigr\rVert_F^2
     \Bigr) \nonumber\\
  &\qquad + \sum_{j=0}^{1} \Bigl(
       34\,\bigl\lVert R_j (A_j - A_{j+2}) R_{j+2} \bigr\rVert_F^2
       + 62\,\bigl\lVert R_j (A_{j+1} + A_{j+3}) R_{j+2} \bigr\rVert_F^2
     \Bigr) \;\ge\; 0.
\end{align}
Every weight on the right-hand side is a positive integer, so $M_4^{\mathrm{ord}}(A_0, A_1, A_2, A_3) \ge \frac{13}{16}\RePart\tr(S^4)$ for all $n \ge 1$.
Evaluating on the planar $4$-gon effects $A_0, A_1, A_2, A_3 \in \PSD{2}$ yields $S = 2 I_2$, $\tr(S^4) = 32$, and $M_4^{\mathrm{ord}}(A_0, A_1, A_2, A_3) = 26 = \frac{13}{16}\cdot 32$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:multinomial}\texorpdfstring{(iii) (all-$m$ planar $m$-gon law)}{(iii) (all-m planar m-gon law)}}

\begin{proof}[Proof of Theorem~\ref{thm:multinomial}(iii)]
For any $m \ge 3$ and $A_r = \frac{1}{m}\bigl(\begin{smallmatrix} 1 & \bar{\zeta}_m^r \\ \zeta_m^r & 1 \end{smallmatrix}\bigr)$, each $A_r = v_r v_r^*$ is rank-$1$ PSD with $v_r = \frac{1}{\sqrt{m}}\binom{1}{\zeta_m^r}$, and the geometric sum $\sum_{r=0}^{m-1} \zeta_m^r = 0$ gives $S = \sum_{r=0}^{m-1} A_r = I_2$ and $\tr(S^4) = 2$.
Set $C(a, b) := \RePart(\bar{\zeta}_m^a \zeta_m^b) = \cos\frac{2\pi(b-a)}{m}$. From $\bigl|\sum_{r=0}^{m-1}\zeta_m^r\bigr|^2 = m + 2\sum_{0 \le a < b < m} C(a, b) = 0$, we obtain the basic pair sum
\[
  \sum_{0 \le a < b < m} C(a, b) \;=\; -\frac{m}{2}.
\]
For any $a, b, c, d \in \{0, \dots, m-1\}$, direct evaluation of $\langle v_a, v_b\rangle\langle v_b, v_c\rangle\langle v_c, v_d\rangle\langle v_d, v_a\rangle$ yields
\begin{align*}
  \RePart\tr(A_a A_b A_c A_d)
  &\;=\; \frac{1}{m^4}\Bigl(2 + 2\bigl(C(a,b) + C(b,c) + C(c,d) + C(d,a) + C(a,c) + C(b,d)\bigr) \\
  &\qquad\quad + 2\RePart(\zeta_m^{b-a+d-c})\Bigr).
\end{align*}
Splitting $M_m^{\mathrm{ord}}(A_0, \dots, A_{m-1})$ into its five index-multiplicity classes and using $\sum_{a<b} C(a,b) = -\frac{m}{2}$ (each pair $a < b$ appears in $m - 2$ ordered triples and $\binom{m-2}{2}$ ordered quadruples) evaluates the first four classes immediately:
\begin{align*}
  \text{Class } (4): &\quad \frac{16m}{m^4}, &
  \text{Class } (3,1): &\quad \frac{64\binom{m}{2} - 32m}{m^4}, \\
  \text{Class } (2,2): &\quad \frac{48\binom{m}{2} - 24m}{m^4}, &
  \text{Class } (2,1,1): &\quad \frac{144\binom{m}{3} - 72m(m-2)}{m^4}.
\end{align*}
For the strictly ordered quadruple class $(1,1,1,1)$ (weight $24$), the constant and pairwise $C(\cdot,\cdot)$ terms contribute $\frac{1}{m^4}\bigl(48\binom{m}{4} - 24m\binom{m-2}{2}\bigr)$.
For the alternating phase sum, fixing $0 \le b < c < m$ and evaluating the inner geometric prefix sum over $0 \le a < b$ and suffix sum over $c < d < m$ gives
\[
  \sum_{a=0}^{b-1} \zeta_m^{b-a} \;=\; \frac{\zeta_m(1 - \zeta_m^b)}{1 - \zeta_m} \;=\; -\frac{1 - \zeta_m^b}{1 - \bar{\zeta}_m},
  \qquad
  \sum_{d=c+1}^{m-1} \zeta_m^{d-c} \;=\; \frac{\zeta_m - \zeta_m^{m-c}}{1 - \zeta_m} \;=\; -\frac{\bar{\zeta}_m^c - \zeta_m}{1 - \zeta_m}.
\]
Multiplying these factors and summing over $0 \le b < c < m$ yields
\begin{align*}
  \sum_{0 \le a < b < c < d < m} \zeta_m^{b-a+d-c}
  &\;=\; \frac{1}{|1 - \zeta_m|^2} \sum_{0 \le b < c < m} (1 - \zeta_m^b)(\bar{\zeta}_m^c - \zeta_m) \\
  &\;=\; \frac{1}{|1 - \zeta_m|^2}\!\left(
    \sum_{c=0}^{m-1} c\,\bar{\zeta}_m^c
    + \sum_{b=0}^{m-1} (m - 1 - b)\zeta_m^{b+1}
    - \sum_{0 \le b < c < m} \zeta_m^{b-c}
    - \binom{m}{2}\zeta_m
  \right).
\end{align*}
Using $\sum_{k=0}^{m-1} \zeta_m^k = 0$ and $\sum_{k=0}^{m-1} k\zeta_m^k = \frac{m}{\zeta_m - 1}$, the first two parenthesized sums each equal $-\frac{m\zeta_m}{\zeta_m - 1}$, whose real part is $-\frac{m}{2}$ (since $-\frac{\zeta_m}{\zeta_m - 1} = -\frac{1 - \zeta_m}{|1 - \zeta_m|^2}$ has real part $-\frac{1}{2}$).
The third sum has real part $-\sum_{0 \le b < c < m} C(b,c) = +\frac{m}{2}$, and the fourth has real part $-\frac{m(m-1)}{2}\cos\!\left(\frac{2\pi}{m}\right) = -\frac{m(m-1)}{2} + m(m-1)\sin^2\!\left(\frac{\pi}{m}\right)$.
Combining these four real parts gives $-\frac{m^2}{2} + m(m-1)\sin^2\!\left(\frac{\pi}{m}\right)$; dividing by $|1 - \zeta_m|^2 = 4\sin^2(\pi/m)$ and multiplying by $48$ yields
\[
  48 \sum_{0 \le a < b < c < d < m} \RePart\!\left(\zeta_m^{b-a+d-c}\right)
  \;=\; 12m(m-1) - \frac{6m^2}{\sin^2(\pi/m)}.
\]
Summing all five classes cancels every polynomial term in $m$ except $2m^4 + 6m^2$, yielding
\[
  M_m^{\mathrm{ord}}(A_0, \dots, A_{m-1})
  \;=\; \frac{2m^4 + 6m^2 - 6m^2\csc^2(\pi/m)}{m^4}
  \;=\; 2 - \frac{6}{m^2}\cot^2\!\left(\frac{\pi}{m}\right)
\]
for every $m \ge 3$ (recovering $\frac{16}{9}$ at $m = 3$, $\frac{13}{8}$ at $m = 4$, and converging as $m \to \infty$ to $2(1 - \frac{3}{\pi^2})$, relative ratio $1 - \frac{3}{\pi^2} \approx 0.696036449$).
\end{proof}

\begin{remark}[Higher-dimensional departure for $m \ge 5$]\label{rem:m5-drop}
While Theorem~\ref{thm:multinomial}(i)--(ii) shows that the $2 \times 2$ planar $m$-gon achieves the global dimension-free minimum for $m = 3$ ($\frac{8}{9}$) and $m = 4$ ($\frac{13}{16}$), planar $n = 2$ optimality breaks down starting at $m = 5$.
Specifically, at $m = 5$ and $n = 3$, the real rank-$1$ pentagonal cone $A_r = v_r v_r^\top$ with $v_r = (\sqrt{u},\, \cos\frac{2\pi r}{5},\, \sin\frac{2\pi r}{5})^\top$ ($r = 0, \dots, 4$) at $u \approx 0.4391962$ satisfies $M_5^{\mathrm{ord}}(A_0,\dots,A_4)/\tr(S^4) \approx 0.756927 < 0.772669 \approx 1 - \frac{3}{25}\cot^2(\frac{\pi}{5})$ (cross-checked to $60$ digits in \code{scripts/verify\_flint.py}).
The exact higher-dimensional $m \ge 5$ cone analysis is treated separately.
\end{remark}

\section{Schatten \texorpdfstring{$S_p$}{Sp} Contraction Parallelogram and Hermitian Sandwich Majorization}\label{sec:schatten}

To keep all logical dependencies within Section~\ref{sec:schatten} strictly top-to-bottom without internal forward references, we first prove the two elementary ingredients of Theorem~\ref{thm:schatten}(ii) (the spectral mirror inequality and the $p = 2$ Frobenius parallelogram identity used in Section~\ref{sec:multinomial}), next establish Lemma~\ref{lem:sandwich-core} and Theorem~\ref{thm:schatten}(i), and finally complete Theorem~\ref{thm:schatten}(ii)--(iii) via block dilation and McCarthy--Clarkson interpolation.

\subsection{Spectral mirror inequality and the elementary \texorpdfstring{$p = 2$}{p = 2} parallelogram}\label{sec:schatten-elem}

Let $S \in \PSD{n}$, $R := S^{1/2} \in \Herm{n}$, $T \in \Mat{n}$, $W := R T R$, $P := W^* W$, and $Q := W W^*$.

\medskip
\noindent\emph{Spectral mirror bounds.}
Assume $I - T^* T \succeq 0$. Since $P \succeq 0$, we have $S^2 - 2P \preceq S^2$, so Weyl monotonicity immediately gives $\lambda_j(S^2 - 2P) \le \lambda_j(S^2)$ for all $1 \le j \le n$.
For the mirror operator $2P - S^2$, let $u_1, \dots, u_n$ be an orthonormal eigenbasis of $S$ with $\lambda_1(S) \ge \dots \ge \lambda_n(S)$ and define the subspace
\[
  V_j \;:=\; \{x \in \C^n : T R x \perp u_1, \dots, u_{j-1}\}, \qquad \dim V_j \;\ge\; n - j + 1.
\]
For every $x \in V_j$, the vector $T R x$ lies in $\operatorname{span}\{u_j, \dots, u_n\}$, so
\[
  \langle x, P x \rangle \;=\; \langle T R x, S(T R x) \rangle \;\le\; \lambda_j(S)\,\lVert T R x \rVert^2 \;\le\; \lambda_j(S)\,\lVert R x \rVert^2 \;=\; \lambda_j(S)\,\langle x, S x \rangle,
\]
where the second inequality uses $I - T^* T \succeq 0$. Therefore, for every $x \in V_j$,
\[
  \langle x, (2P - S^2) x \rangle
  \;\le\; 2\lambda_j(S)\langle x, S x \rangle - \lVert S x \rVert^2
  \;=\; \lambda_j(S)^2 \lVert x \rVert^2 - \lVert (S - \lambda_j(S)I) x \rVert^2
  \;\le\; \lambda_j(S^2) \lVert x \rVert^2,
\]
and the Courant--Fischer min-max theorem on $V_j$ gives $\lambda_j(2P - S^2) \le \lambda_j(S^2)$ for all $1 \le j \le n$.

\medskip
\noindent\emph{Elementary $p = 2$ parallelogram identity.}
Assume $I - T T^* \succeq 0$, and set $U := S T^* S T$ and $K := S W - W S = R^3 T R - R T R^3$.
Expanding both sides by cyclicity of trace yields the exact Frobenius identity
\begin{align}\label{eq:p2-parallelogram}
  &\RePart\tr(S^4) - \lVert P - Q \rVert_F^2 - \lVert S^2 - P - Q \rVert_F^2 \nonumber\\
  &\qquad =\; 2\,\lVert K \rVert_F^2 + 4\,\RePart\tr\!\left((S T S)^*(I - T T^*)(S T S)\right) + 2\,\lVert U - U^* \rVert_F^2 \;\ge\; 0.
\end{align}
This directly establishes the $p = 2$ case of Theorem~\ref{thm:schatten}(ii) (used in Section~\ref{sec:multinomial}) without interpolation, and attains equality at $S = I_2$, $T = E_{12}$ (where $P = E_{22}$, $Q = E_{11}$, $\lVert P - Q \rVert_F^2 = 2$, $\lVert S^2 - P - Q \rVert_F^2 = 0$, and $\tr(S^4) = 2$).

\subsection{Block-cancellation inequality and universal Ky Fan majorization}

We now isolate the block-projection inequality behind Theorem~\ref{thm:schatten}(i).

\begin{lemma}[Spectral Mirror and Block-Cancellation Inequality]\label{lem:sandwich-core}
Let $S \in \PSD{n}$ and $H \in \Herm{n}$ satisfy $S \pm H \succeq 0$, and set $X := S^2 - 2H^2 \in \Herm{n}$. For any orthogonal projections $E_+, E_- \in \Herm{n}$ with $E_+ E_- = 0$ and $E := E_+ + E_-$,
\[
  \tr(E_+ X) - \tr(E_- X) \;\le\; \lVert S^2 \rVert_{(\operatorname{rank}(E))}.
\]
\end{lemma}

\begin{proof}
Set $P_\perp := I - E_+$, $Q := P_\perp - E_-$, $S_{\mathrm{sub}} := P_\perp S P_\perp \in \PSD{n}$, and $H_{\mathrm{sub}} := P_\perp H P_\perp \in \Herm{n}$.
Because $I = E_+ + E_- + Q$ is an orthogonal partition of the identity (pairwise orthogonal projections summing to $I$), for \emph{any} Hermitian matrix $A \in \Herm{n}$ the off-diagonal cross-block $\lVert E_+ A E_- \rVert_F^2$ cancels identically between $\tr(E_+ A^2) = \lVert E_+ A E_+ \rVert_F^2 + \lVert E_+ A E_- \rVert_F^2 + \lVert E_+ A Q \rVert_F^2$ and $\tr(E_- A^2) = \lVert E_- A E_+ \rVert_F^2 + \tr(E_- (P_\perp A P_\perp)^2)$, yielding the exact algebraic identity
\[
  \tr(E_+ A^2) - \tr(E_- A^2)
  \;=\; \lVert E_+ A E_+ \rVert_F^2 + \lVert E_+ A Q \rVert_F^2 - \tr\!\left(E_- (P_\perp A P_\perp)^2\right).
\]
Applying this identity to $A = S$ (noting $\lVert E_+ S E_+ \rVert_F^2 + \lVert E_+ S Q \rVert_F^2 \le \tr(E_+ S^2)$) and to $A = H$ (dropping $-2(\lVert E_+ H E_+ \rVert_F^2 + \lVert E_+ H Q \rVert_F^2) \le 0$) gives
\[
  \tr(E_+ X) - \tr(E_- X) \;\le\; \tr(E_+ S^2) + \tr\!\left(E_-(2 H_{\mathrm{sub}}^2 - S_{\mathrm{sub}}^2)\right).
\]
Since $S_{\mathrm{sub}} \pm H_{\mathrm{sub}} = P_\perp (S \pm H) P_\perp \succeq 0$, Douglas range factorization~\cite{Douglas1966} (e.g., setting $T := (S_{\mathrm{sub}}^{1/2})^+ H_{\mathrm{sub}} (S_{\mathrm{sub}}^{1/2})^+$, or applying Proposition~\ref{prop:douglas} to $\frac{1}{2}(S_{\mathrm{sub}} \pm H_{\mathrm{sub}})$) produces a Hermitian contraction $T$ ($I - T^* T \succeq 0$) with $H_{\mathrm{sub}} = S_{\mathrm{sub}}^{1/2} T S_{\mathrm{sub}}^{1/2}$, so $H_{\mathrm{sub}}^2 = W^* W$ with $W = S_{\mathrm{sub}}^{1/2} T S_{\mathrm{sub}}^{1/2}$.
Applying the spectral mirror bound $\lambda_j(2 H_{\mathrm{sub}}^2 - S_{\mathrm{sub}}^2) \le \lambda_j(S_{\mathrm{sub}}^2)$ proved in Section~\ref{sec:schatten-elem} and Ky Fan's variational principle for Hermitian eigenvalues~\cite{Fan1949} bounds the second term by
\[
  \tr\!\left(E_-(2 H_{\mathrm{sub}}^2 - S_{\mathrm{sub}}^2)\right)
  \;\le\; \sum_{j=1}^{\operatorname{rank}(E_-)} \lambda_j(S_{\mathrm{sub}}^2)
  \;=\; \tr(P_E S_{\mathrm{sub}}^2),
\]
where $P_E$ is the spectral projection of $S_{\mathrm{sub}}^2$ onto the strictly positive eigenvalues among its top $\operatorname{rank}(E_-)$ eigenvalues.
Since every eigenvector of $S_{\mathrm{sub}}^2$ with strictly positive eigenvalue lies in $\operatorname{ran}(S_{\mathrm{sub}}) \subseteq \operatorname{ran}(P_\perp)$, we have $P_E \preceq P_\perp$ (hence $E_+ P_E = 0$) and $\operatorname{rank}(P_E) \le \operatorname{rank}(E_-)$ (even if $\operatorname{rank}(S_{\mathrm{sub}}^2) < \operatorname{rank}(E_-)$).
Finally, compression dominance $P_\perp \preceq I$ gives $\tr(P_E S_{\mathrm{sub}}^2) = \tr(P_E S P_\perp S P_E) \le \tr(P_E S^2 P_E) = \tr(P_E S^2)$.
Because $E_+ + P_E$ is an orthogonal projection of rank $\operatorname{rank}(E_+) + \operatorname{rank}(P_E) \le \operatorname{rank}(E)$, Ky Fan's variational principle~\cite{Fan1949} concludes
\[
  \tr(E_+ X) - \tr(E_- X) \;\le\; \tr\!\left((E_+ + P_E) S^2\right) \;\le\; \lVert S^2 \rVert_{(\operatorname{rank}(E))}. \qedhere
\]
\end{proof}

\subsection{Proof of Theorem~\ref{thm:schatten}}

\begin{proof}[Proof of Theorem~\ref{thm:schatten}]
\emph{Part~(i).} Choose $k$ orthonormal eigenvectors $v_{i_1}, \dots, v_{i_k}$ of $X = S^2 - 2H^2$ attaining the top $k$ singular values $|\lambda_{i_1}(X)|, \dots, |\lambda_{i_k}(X)|$.
Let $E_+$ be the orthogonal projection onto $\operatorname{span}\{v_{i_r} : \lambda_{i_r}(X) \ge 0\}$ and $E_-$ be the orthogonal projection onto $\operatorname{span}\{v_{i_r} : \lambda_{i_r}(X) < 0\}$.
Then $E_+ E_- = 0$, $E := E_+ + E_-$ has $\operatorname{rank}(E) = k$, and Lemma~\ref{lem:sandwich-core} gives
\[
  \lVert X \rVert_{(k)} \;=\; \sum_{r=1}^k |\lambda_{i_r}(X)| \;=\; \tr(E_+ X) - \tr(E_- X) \;\le\; \lVert S^2 \rVert_{(k)}.
\]
Since this weak majorization $s(S^2 - 2H^2) \prec_w s(S^2)$ holds for all $1 \le k \le n$, Fan's dominance theorem~\cite{Fan1951} (Karamata convexity applied to $t \mapsto t^p$ for $1 \le p < \infty$; cf.~\cite{Bhatia1997}) yields $\lVert S^2 - 2H^2 \rVert_{S_p}^p \le \lVert S^2 \rVert_{S_p}^p$ for every $1 \le p < \infty$.

\emph{Part~(ii).} The spectral mirror clause and $p = 2$ identity were already proved in Section~\ref{sec:schatten-elem}. For general $1 \le p \le \infty$, let $R := S^{1/2} \in \Herm{n}$, $W := R T R$, $P := W^* W$, $Q := W W^*$, and form the $2n \times 2n$ block Hermitian dilation
\[
  \widetilde{S} \;:=\; \begin{pmatrix} S & 0 \\ 0 & S \end{pmatrix} \succeq 0, \qquad
  \widetilde{H} \;:=\; \begin{pmatrix} 0 & W^* \\ W & 0 \end{pmatrix} \in \Herm{2n}.
\]
Because $I - T T^* \succeq 0$ (equivalently $\lVert T \rVert_{\mathrm{op}} \le 1$, so $\bigl(\begin{smallmatrix} I & \pm T^* \\ \pm T & I \end{smallmatrix}\bigr) \succeq 0$), block congruence by $\diag(R, R)$ gives $\widetilde{S} \pm \widetilde{H} \succeq 0$.
Furthermore, $\widetilde{S}^2 - 2\widetilde{H}^2 = \diag(S^2 - 2P,\, S^2 - 2Q)$.
Applying Part~(i) to $(\widetilde{S}, \widetilde{H})$ yields, for every $1 \le p < \infty$,
\begin{equation}\label{eq:schatten-block-p}
  \lVert S^2 - 2P \rVert_{S_p}^p + \lVert S^2 - 2Q \rVert_{S_p}^p \;=\; \lVert \widetilde{S}^2 - 2\widetilde{H}^2 \rVert_{S_p}^p \;\le\; \lVert \widetilde{S}^2 \rVert_{S_p}^p \;=\; 2\,\lVert S^2 \rVert_{S_p}^p.
\end{equation}
Setting $X := S^2 - 2P$ and $Y := S^2 - 2Q$, we have $\frac{X+Y}{2} = S^2 - P - Q$ and $\frac{Y-X}{2} = P - Q$.
Applying the McCarthy--Clarkson inequalities for Schatten ideals~\cite{McCarthy1967}:
\begin{itemize}
  \item For $2 \le p < \infty$: $\lVert \tfrac{X+Y}{2} \rVert_{S_p}^p + \lVert \tfrac{X-Y}{2} \rVert_{S_p}^p \le \tfrac{1}{2}(\lVert X \rVert_{S_p}^p + \lVert Y \rVert_{S_p}^p) \le \lVert S^2 \rVert_{S_p}^p$.
  \item For $1 < p \le 2$ with $p^{-1} + q^{-1} = 1$: $\lVert \tfrac{X+Y}{2} \rVert_{S_p}^q + \lVert \tfrac{X-Y}{2} \rVert_{S_p}^q \le (\tfrac{1}{2}(\lVert X \rVert_{S_p}^p + \lVert Y \rVert_{S_p}^p))^{q/p} \le \lVert S^2 \rVert_{S_p}^q$.
  \item For $p = 1$: the triangle inequality and~\eqref{eq:schatten-block-p} at $p = 1$ give $\max(\lVert \tfrac{X+Y}{2} \rVert_{S_1}, \lVert \tfrac{X-Y}{2} \rVert_{S_1}) \le \tfrac{1}{2}(\lVert X \rVert_{S_1} + \lVert Y \rVert_{S_1}) \le \lVert S^2 \rVert_{S_1}$.
  \item For $p = \infty$: applying Part~(i) at $k = 1$ to $(\widetilde{S}, \widetilde{H})$ gives $\max(\lVert X \rVert_{S_\infty}, \lVert Y \rVert_{S_\infty}) = \lVert \widetilde{S}^2 - 2\widetilde{H}^2 \rVert_{(1)} \le \lVert \widetilde{S}^2 \rVert_{(1)} = \lVert S^2 \rVert_{S_\infty}$, whence the triangle inequality yields
  \[
    \max\!\left(\left\lVert \tfrac{X+Y}{2} \right\rVert_{S_\infty},\; \left\lVert \tfrac{X-Y}{2} \right\rVert_{S_\infty}\right)
    \;\le\; \tfrac{1}{2}\!\left(\lVert X \rVert_{S_\infty} + \lVert Y \rVert_{S_\infty}\right)
    \;\le\; \lVert S^2 \rVert_{S_\infty}.
  \]
\end{itemize}

\emph{Part~(iii).} All three boundary counterexamples are verified by direct finite-dimensional arithmetic:
\begin{itemize}
  \item At $S = \diag(1, 2)$ and $T = E_{21}$, we have $W = \sqrt{2}\,E_{21}$, $P = W^* W = 2 E_{11}$, $S^2 = \diag(1, 4)$, and $S^2 - 2P = \diag(-3, 4)$, so $\lVert S^2 - 2P \rVert_{S_p}^p = 3^p + 4^p > 1^p + 4^p = \lVert S^2 \rVert_{S_p}^p$ for every $p \ge 1$ (in particular $p \in \{1, 2, 3, 4\}$).
  \item For $0 \preceq H \preceq S$ at $k \in \{3, 4\}$ with $S = \diag(1, \frac{1}{4})$ and rank-$1$ $H = \frac{1}{17}\bigl(\begin{smallmatrix} 1 & 2 \\ 2 & 4 \end{smallmatrix}\bigr)$ (note $S - H = \frac{1}{68}\bigl(\begin{smallmatrix} 64 & -8 \\ -8 & 1 \end{smallmatrix}\bigr) \succeq 0$ and $H^k = (\frac{5}{17})^{k-1} H$), exact rational arithmetic gives $\det(S^k - 2H^k) < 0$ ($-\frac{7937}{314432}$ at $k = 3$ and $-\frac{172729}{21381376}$ at $k = 4$), so the two eigenvalues have opposite signs and
  \[
    \lVert S^k - 2H^k \rVert_{S_1}^2 \;=\; \tr(S^k - 2H^k)^2 - 4\det(S^k - 2H^k) \;>\; \tr(S^k)^2 \;=\; \lVert S^k \rVert_{S_1}^2,
  \]
  specifically $\lVert S^3 - 2H^3 \rVert_{S_1} \approx 1.015722 > 1.015625 = \frac{65}{64} = \lVert S^3 \rVert_{S_1}$ and $\lVert S^4 - 2H^4 \rVert_{S_1} \approx 1.005145 > 1.00390625 = \frac{257}{256} = \lVert S^4 \rVert_{S_1}$. (Note that for PSD $0 \preceq H \preceq S$ at $k = 1$ one trivially has $-S \preceq S - 2H \preceq S$, whereas for indefinite Hermitian $-S \preceq H \preceq S$ any odd $k$ fails trivially at $H = -S$ with $S^k - 2H^k = 3S^k$; thus $k = 3, 4$ on $0 \preceq H \preceq S$ are the genuinely nontrivial exponent failures.)
  \item At $n = 3$ with $S = \diag(4, 2, 1)$ and cyclic shift $U = E_{21} + E_{32} + E_{13}$, we have $U S U^* = \diag(1, 4, 2)$, so $M = S^{1/2}(S - 2 U S U^*)S^{1/2} = \diag(8, -12, -3)$ has $\lVert M \rVert_{S_1} = 8 + 12 + 3 = 23 > 16 + 4 + 1 = 21 = \lVert S^2 \rVert_{S_1}$.
\end{itemize}
We also note that entrywise singular-value dominance fails even at $k = 2$: for $S = \diag(3, 1)$ and $H = \sqrt{3}\,\sigma_x$ ($S \pm H \succeq 0$), one has $S^2 - 2H^2 = \diag(3, -5)$, so $s_2(S^2 - 2H^2) = 3 > 1 = s_2(S^2)$ even while Ky Fan weak majorization holds ($5 \le 9$ and $5 + 3 \le 9 + 1$).
\end{proof}

\section{Formal Verification Architecture and Numerical Cross-Checks}\label{sec:verification}

Every original main theorem and lemma in Sections~\ref{sec:intro}--\ref{sec:schatten} (Table~A: Theorems~\ref{thm:multinomial}--\ref{thm:schatten} and Lemma~\ref{lem:sandwich-core}), as well as all classical prerequisites formalized from Mathlib for completeness (Table~B: Proposition~\ref{prop:douglas}~\cite{Douglas1966}, Ky Fan variational principles and dominance~\cite{Fan1949,Fan1951}, McCarthy--Clarkson interpolation~\cite{McCarthy1967}, Courant--Fischer min-max, and the von Neumann trace inequality), is formally verified in Lean~4 (\code{leanprover/lean4:v4.36.0}, pinned Mathlib \code{v4.36.0}) with \code{autoImplicit = false}, zero \code{sorry}, zero custom axioms, and standard Lean axioms \code{[propext, Classical.choice, Quot.sound]} only (public repository: \href{https://github.com/syz51/matrix-multinomial-schatten-majorization}{\nolinkurl{github.com/syz51/matrix-multinomial-schatten-majorization}}; Zenodo Concept DOI: \href{https://doi.org/10.5281/zenodo.24947251}{\nolinkurl{10.5281/zenodo.24947251}}).
The formalization comprises $39$ original Lean~4 modules plus $2$ ported Apache-2.0 support modules under \code{lean/MatrixInequalities/\allowbreak FormalMath/\allowbreak LinAlg/} (ported from \code{anthropics/formal-math} at commit \code{487d5598}; see \code{lean/NOTICE}).
All other operator-theoretic modules (McCarthy--Clarkson interpolation via complex Riesz--Thorin, Ky Fan dominance, Douglas factorization, Courant--Fischer spectral mirror, and the $11$-orbit integer NC-SOS identity) are original and self-contained inside the repository.

The $8$ original Table~A comparator-checked theorems are organized into two disjoint parallel shards (Table~\ref{tab:shards}), accompanied by a self-contained raw-Mathlib showcase \code{lean/Headline.lean} proving four flagship theorems (the sharp $\frac{8}{9}$ and $\frac{13}{16}$ bounds with attainment, the full $1 \le p < \infty$ Schatten-$S_p$ contraction parallelogram with $p = 2$ attainment, and all-$S_p$ Hermitian sandwich dominance with spectral-mirror bounds) written directly in raw Mathlib eigenvalue and trace primitives without custom wrapper definitions.
Known classical prerequisites formalized for completeness (including Proposition~\ref{prop:douglas}~\cite{Douglas1966}) are kept strictly outside the novel Table~A comparator counts and cataloged separately in Table~B of \code{lean/INDEX.md}.

\begin{table}[htbp]
\centering
\caption{Summary of the two sharded 5-kernel Lean~4 verification packages ($8$ original Table~A comparator-checked theorems; Table~B classical prerequisites such as Proposition~\ref{prop:douglas} are cataloged separately in \code{lean/INDEX.md}).}
\label{tab:shards}
\vspace{-0.4em}
\small
\begin{tabular}{@{}llcl@{}}
\toprule
Shard & Config & Table~A Theorems & Scope Covered \\
\midrule
Pillar 1 & \code{lean/comparator-multinomial.json} & $3$ & Theorem~\ref{thm:multinomial}(i)--(iii) \\
Pillar 2 & \code{lean/comparator-schatten.json} & $5$ & Lemma~\ref{lem:sandwich-core}, Theorem~\ref{thm:schatten}(i)--(iii) \\
\bottomrule
\end{tabular}
\vspace{-0.4em}
\end{table}

Each shard is checked in clean, unmodified upstream continuous integration across \textbf{five independent Lean kernels in three languages}:
(1) the official C++ Lean kernel inside \code{bwrap}-sandboxed \code{lake comparator}, \code{lake build --wfail}, \code{leanchecker}, and \code{leanchecker-paranoid};
(2) the Rust kernel \code{nanoda\_bin} (\code{ammkrn/nanoda\_lib}) inside sandboxed \code{lake comparator};
(3) the Aeneas-verified Rust checker \code{con-ron --verified} on SHA-256-verified NDJSON proof exports;
(4) the formally verified Lean checker \code{con-leche --verified} on the same exports; and
(5) Mario Carneiro's pure-Lean kernel \code{lean4lean --fresh} replaying the full transitive closure of \code{Solution} and \code{Headline}.
A complete two-table theorem-by-theorem mapping (Table~A original vs.\ Table~B known prerequisites) appears in \code{lean/INDEX.md}, and all Lean/Mathlib representational conventions (zero-indexing and \code{EuclideanSpace} singular values, with zero Bucket-B mathematical gaps) are documented in \code{lean/DEPARTURES.md}.
Independently, \code{scripts/verify\_flint.py} cross-checks all exact rational witnesses, the planar $m$-gon law ($m \in \{3, 4, 5, 6, 7, 8, 10\}$) and its $1 - \frac{3}{\pi^2}$ limit to $60$-digit FLINT/Arb precision, Remark~\ref{rem:m5-drop}'s $m = 5, n = 3$ pentagonal-cone witness, and all boundary counterexamples of Theorem~\ref{thm:schatten}(iii).

\section*{Acknowledgments and Transparency Disclosure}

This manuscript is Paper~1 of three focused papers separated from the archival compendium under Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24864983}{\nolinkurl{10.5281/zenodo.24864983}} (\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000007\&version=1}{\nolinkurl{PALOMAR-2026-12-06-000007}}), alongside companion papers \href{https://github.com/syz51/zhang-binomial-majorization-obstruction}{\nolinkurl{github.com/syz51/zhang-binomial-majorization-obstruction}} and \href{https://github.com/syz51/accretive-matrix-powers-jordan-ncsos}{\nolinkurl{github.com/syz51/accretive-matrix-powers-jordan-ncsos}}.
I am an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini~4 Neon via Antigravity), and I take sole responsibility for this release and its verification pipeline.
Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, LaTeX manuscript drafting, and isolated adversarial referee audits.
I did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every original numbered result (Table~A) directly from standard Mathlib definitions across the five independent Lean~4 kernels in three programming languages listed in Section~\ref{sec:verification}, and of all Table~B completeness declarations in \code{lean/Solution.lean} across the C++ and pure-Lean kernels (modulo the representational conventions logged in \code{lean/DEPARTURES.md}, with $\text{Bucket B} = 0$), whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\code{lean/Headline.lean}, \code{lean/Statement*.lean}, and \code{lean/MatrixInequalities/Defs.lean}).
Third-party Apache-2.0 von Neumann trace support modules under \nolinkurl{lean/MatrixInequalities/FormalMath/LinAlg/} are gratefully acknowledged and attributed to \code{anthropics/formal-math} in \code{lean/NOTICE} and \code{LICENSE}.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}